\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=0.98in,bottom=0.95in,left=1.05in,right=1.05in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor}
\usepackage[colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{182E46}
\definecolor{accent}{HTML}{006C66}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Linear Bits for Interval LIS and LDS Tables},pdfauthor={Muhammad Meeran}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}
\newcommand{\LIS}{\operatorname{LIS}}
\newcommand{\LDS}{\operatorname{LDS}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{accent} COMBINATORICS AND ALGORITHMS}\hfill{\small 4 January 2027}\par
\vspace{4pt}{\color{accent}\hrule height .8pt}\vspace{13pt}
\noindent{\LARGE\bfseries\color{ink}Linear Bits for Interval LIS and LDS Tables}\par
\medskip
\noindent\textbf{Muhammad Meeran}\quad Independent researcher, United States\\[1pt]
\href{mailto:muhammadmeeran2003@gmail.com}{\small\texttt{muhammadmeeran2003@gmail.com}}
\par\medskip
\noindent{\small\textbf{Contribution.} The contributor directed the investigation. AI tools developed the proofs and wrote the text. Section~\ref{verification} describes the checks and their limits.\par}
\medskip
\noindent{\small\textbf{Abstract.} For a permutation of length $n$, record the length of a longest increasing subsequence in every contiguous interval. We prove that this table takes $\Theta(n)$ bits in the worst case. The same bound holds when all decreasing lengths are included. Thus the number of CID equivalence classes is $2^{\Theta(n)}$, giving a partial answer to a question of Menon and Singh. The key estimate bounds sums of chain lengths among the nonzero mixed differences across each cut. If the permutation is hidden and a probe returns one interval LIS length, exact recovery of the increasing table needs $\Theta(n)$ adaptive probes or $n^2/8+O(n)$ probes fixed in advance. With a linear probe budget the optimal number of rounds is $\Theta(\log\log n)$. We also exhibit two permutations that agree on both monotone lengths on every interval of letters yet are K-Knuth inequivalent. A computer-assisted census shows that the first such examples have length thirteen.\par}

\section{The counting problem}
Specifying an arbitrary permutation of length $n$ requires $\Theta(n\log n)$ bits of information. Even if a table of all interval scores can be reduced to a linear number of points, recording their coordinates directly can still cost that many bits. How much of the permutation does this table remember?

Let $p$ be a permutation of $0,\dots,n-1$. Write $p[l:r]$ for the subword in positions $l,\ldots,r-1$. Define
\[
 F_p(l,r)=\LIS(p[l:r]),\qquad 0\le l\le r\le n.
\]
LIS and LDS denote the lengths of a longest strictly increasing and a longest strictly decreasing subsequence, respectively. Let $\bar p_i=n-1-p_i$. Write $A_n$ for the number of distinct tables $F_p$ and $C_n$ for the number of pairs $(F_p,F_{\bar p})$. Equality of these objects is CI and CID equivalence, respectively, in the terminology of Bloom and Saracino \cite[pp.~3--4]{bs}.

\begin{thm}\label{main}
For $n\ge1$,
\[
 2^{n-1}\le A_n\le C_n\le A_n^2,\qquad \log_2 A_n=O(n).
\]
Both $A_n^{1/n}$ and $C_n^{1/n}$ have finite limits. There is an explicit linear-bit representation from which all nonzero mixed differences can be recovered in linear time on a word RAM.
\end{thm}

Menon and Singh \cite[Cor.~4.17, Prop.~4.18 and \S5(3), pp.~16--17]{ms} ask how many classes arise from the longest subsequences with each prescribed descent set. These classes are exactly the ones counted by $C_n$. Their recording-tableau invariant gives an upper bound by the number of involutions \cite[Thm.~4, pp.~719--720]{knuth}, which grows superexponentially even when restricted to perfect matchings of even size. Theorem~\ref{main} determines the exponential order. Exact formulas and the values of the two limits remain open here.

For the elementary bounds, a table reveals every adjacent comparison. Any up-down pattern occurs by making each new key a fresh minimum or maximum and then standardizing. Projection and complementation give the two other inequalities. As also noted in the registry abstract of He \cite{he}, direct sums retain the separate tables on restriction, so both counts are supermultiplicative. Fekete's lemma gives the limits once the upper bound is proved.

The storage conclusion extends to words with ties. Rank by key, breaking ties by decreasing position. For the other direction reverse the key order and again break ties by decreasing position. This second ranking need not be the complement of the first. The counts in the theorem concern permutations.

\section{From scores to crossing edges}
Suppose a new key arrives at position $t$. Write $G(l,t)=F_p(l,t+1)-F_p(l,t)$. Place an edge $(i,t)$ for $i<t$ if $G(i+1,t)-G(i,t)=1$. We recall the representation and prove the extra constraints we need.

\begin{lem}\label{matching}
There is at most one edge per start and at most one per end. For the resulting set $E$,
\[
 F_p(l,r)=r-l-\#\{(i,t)\in E:l\le i<t<r\}.
\]
Restricting to a subinterval preserves exactly its internal edges.
\end{lem}
\begin{proof}
The patience tails of a sequence are the least attainable last keys at each positive subsequence length. They increase strictly. A fresh key replaces the first larger tail or appends if there is none. Indeed it extends the preceding length and cannot improve a longer one.

Start a scan at $a$. Keep an increasing list of keys with distinct time labels. For every $l\ge a$, retaining labels at least $l$ must give the tails of $p[l:t]$ before step $t$, with an empty list if $l\ge t$. The invariant starts empty. Let $x_1,\ldots,x_m$ be the labels at keys larger than the incoming key. Insert the new key with label $t$, remove the first larger key if present, and at the remaining larger keys put
\[
 y_s=\min\bigl(x_s,\max_{r<s}x_r\bigr),\qquad 2\le s\le m.
\]
For any threshold $l\le t$, an old higher slot remains above threshold exactly when it was above threshold and an earlier higher slot was too. This removes precisely the first qualifying higher tail. The invariant follows.

When $m>0$ this update makes one left-to-right pass of ascending adjacent comparators through $x$, then discards the last output, $\max x$. It loses exactly this one old label if $m>0$. Denote that label by $i$. Then $G(l,t)=\ind{l>i}$, because a qualifying higher tail exists precisely for $l\le i$. Without a loss $G(l,t)=1$. Thus the edges record label losses, giving both uniqueness conditions. Summing the gains proves the formula. The edges form a bipartite matching between two copies of the positions. For example, the permutation $(2,1,0)$ has both $(0,1)$ and $(1,2)$. Each defining difference uses only entries from $[i,t+1)$, which proves restriction.
\end{proof}

For a cut $a\le h\le z$, consider only edges $a\le i<h\le t<z$, strictly ordered by increase in both coordinates. Let $d(e)$ and $e^+(e)$ be the lengths of the longest chains ending and starting at $e$, respectively, including $e$.

\begin{lem}[Cut inequalities]\label{cuts}
For every such cut,
\[
 \sum_e d(e)\le h-a,\qquad \sum_e e^+(e)\le z-h.
\]
Both inequalities continue to hold for any subset of the crossing edges.
\end{lem}
\begin{proof}
Scan the subinterval starting at $a$. For the label list in key order, let $\Phi$ be the sum of the lengths of the longest decreasing subsequences starting at each slot. Equivalently, count pairs of a slot and a positive integer $k$ for which a decreasing subsequence of length $k$ starts there. We show that one update increases $\Phi$ by at most one.

Let $H=\LDS(x)$, zero if $x$ is empty. Use the original suffix indices $2,\ldots,m$ in $y$. Any decreasing sequence in $y$ starting at $s$ lifts to one in $x$ with the same values. In fact $y_s$ occurs among $x_1,\dots,x_s$. For every later selected $u$, the preceding maximum is at least $x_s\ge y_s>y_u$, forcing $y_u=x_u$. A sequence starting in the unchanged prefix cannot use the new largest label $t$, so prefix slots gain no pairs.

For each $1\le k\le H$, every eligible slot $s$ of $y$ was eligible in $x$, and some strictly earlier slot was also eligible. Both $x_s$ and a previous maximum are at least $y_s$ and can start the same continuation. The earliest eligible slot of $x$ is therefore lost at each such $k$. The new label contributes at most $1+H$ pairs. Hence $\Phi$ increases by at most one, and at the cut $\Phi\le h-a$.

The starts of all crossing edges are live at $h$. An increasing pair of labels in key order can never reverse while both labels survive, since the comparators exchange only inversions. Suppose $i<i'$ and $t<t'$ for two crossing edges. If $i$ preceded $i'$ in key order at the cut, the suffix losing $i$ at time $t$ would also contain $i'$, contradicting the maximum-loss rule. Thus a chain ending at $(i,t)$, read backwards, gives a decreasing sequence in the cut list starting at label $i$. Distinct starts give the first inequality.

Reverse both position order and key order in $[a,z)$. This preserves increasing lengths on reflected intervals and sends $(i,t)$ to $(a+z-1-t,a+z-1-i)$ by the mixed difference formula. Chains reverse, proving the second inequality. Deleting edges cannot increase depths.
\end{proof}

\begin{figure}[ht]
\centering\setlength{\unitlength}{.86pt}
\begin{picture}(490,145)
\put(12,51){\color{ink!55}\line(1,0){200}}
{\color{accent}\linethickness{1.45pt}\qbezier(12,51)(12,103)(74.5,103)\qbezier(74.5,103)(137,103)(137,51)}
{\color{ink!60}\linethickness{.9pt}\qbezier(37,51)(37,69)(49.5,69)\qbezier(49.5,69)(62,69)(62,51)}
{\color{accent}\linethickness{1.45pt}\qbezier(62,51)(62,111)(137.0,111)\qbezier(137.0,111)(212,111)(212,51)}
{\color{ink!60}\linethickness{.9pt}\qbezier(87,51)(87,69)(99.5,69)\qbezier(99.5,69)(112,69)(112,51)}
{\color{accent}\linethickness{1.45pt}\qbezier(112,51)(112,86)(149.5,86)\qbezier(149.5,86)(187,86)(187,51)}
{\color{ink!60}\linethickness{.9pt}\qbezier(137,51)(137,69)(149.5,69)\qbezier(149.5,69)(162,69)(162,51)}
\put(124.5,36){\color{ink}\line(0,1){3}}
\put(124.5,42){\color{ink}\line(0,1){3}}
\put(124.5,48){\color{ink}\line(0,1){3}}
\put(124.5,54){\color{ink}\line(0,1){3}}
\put(124.5,60){\color{ink}\line(0,1){3}}
\put(124.5,66){\color{ink}\line(0,1){3}}
\put(124.5,72){\color{ink}\line(0,1){3}}
\put(124.5,78){\color{ink}\line(0,1){3}}
\put(124.5,84){\color{ink}\line(0,1){3}}
\put(124.5,90){\color{ink}\line(0,1){3}}
\put(124.5,96){\color{ink}\line(0,1){3}}
\put(124.5,102){\color{ink}\line(0,1){3}}
\put(124.5,108){\color{ink}\line(0,1){3}}
\put(124.5,114){\color{ink}\line(0,1){3}}
\put(12,51){\color{ink}\circle*{5}}
\put(12,39){\makebox(0,0){\sffamily\small\color{ink} 0}}
\put(12,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 2}}
\put(37,51){\color{ink}\circle*{5}}
\put(37,39){\makebox(0,0){\sffamily\small\color{ink} 1}}
\put(37,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 5}}
\put(62,51){\color{ink}\circle*{5}}
\put(62,39){\makebox(0,0){\sffamily\small\color{ink} 2}}
\put(62,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 1}}
\put(87,51){\color{ink}\circle*{5}}
\put(87,39){\makebox(0,0){\sffamily\small\color{ink} 3}}
\put(87,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 8}}
\put(112,51){\color{ink}\circle*{5}}
\put(112,39){\makebox(0,0){\sffamily\small\color{ink} 4}}
\put(112,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 4}}
\put(137,51){\color{ink}\circle*{5}}
\put(137,39){\makebox(0,0){\sffamily\small\color{ink} 5}}
\put(137,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 7}}
\put(162,51){\color{ink}\circle*{5}}
\put(162,39){\makebox(0,0){\sffamily\small\color{ink} 6}}
\put(162,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 0}}
\put(187,51){\color{ink}\circle*{5}}
\put(187,39){\makebox(0,0){\sffamily\small\color{ink} 7}}
\put(187,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 3}}
\put(212,51){\color{ink}\circle*{5}}
\put(212,39){\makebox(0,0){\sffamily\small\color{ink} 8}}
\put(212,18){\makebox(0,0){\sffamily\bfseries\small\color{accent} 6}}
\put(112,134){\makebox(0,0){\sffamily\bfseries\footnotesize\color{ink} Losses at the cut before position 5}}
\put(248,63){\color{accent}\rule{8.6pt}{8.6pt}}
\put(258,93){\color{ink!65}\rule{8.6pt}{8.6pt}}
\put(268,33){\color{accent}\rule{8.6pt}{8.6pt}}
\put(278,73){\color{ink!65}\rule{8.6pt}{8.6pt}}
\put(288,43){\color{accent}\rule{8.6pt}{8.6pt}}
\put(298,53){\color{ink!65}\rule{8.6pt}{8.6pt}}
\put(248,23){\color{ink!16}\line(0,1){100}}
\put(248,23){\color{ink!16}\line(1,0){100}}
\put(258,23){\color{ink!16}\line(0,1){100}}
\put(248,33){\color{ink!16}\line(1,0){100}}
\put(268,23){\color{ink!16}\line(0,1){100}}
\put(248,43){\color{ink!16}\line(1,0){100}}
\put(278,23){\color{ink!16}\line(0,1){100}}
\put(248,53){\color{ink!16}\line(1,0){100}}
\put(288,23){\color{ink!16}\line(0,1){100}}
\put(248,63){\color{ink!16}\line(1,0){100}}
\put(298,23){\color{ink!16}\line(0,1){100}}
\put(248,73){\color{ink!16}\line(1,0){100}}
\put(308,23){\color{ink!16}\line(0,1){100}}
\put(248,83){\color{ink!16}\line(1,0){100}}
\put(318,23){\color{ink!16}\line(0,1){100}}
\put(248,93){\color{ink!16}\line(1,0){100}}
\put(328,23){\color{ink!16}\line(0,1){100}}
\put(248,103){\color{ink!16}\line(1,0){100}}
\put(338,23){\color{ink!16}\line(0,1){100}}
\put(248,113){\color{ink!16}\line(1,0){100}}
\put(348,23){\color{ink!16}\line(0,1){100}}
\put(248,123){\color{ink!16}\line(1,0){100}}
\put(298,134){\makebox(0,0){\sffamily\bfseries\footnotesize\color{ink} Side 1}}
\put(298,8){\makebox(0,0){\sffamily\footnotesize\color{ink} 6 occupied cells}}
\put(377,83){\color{accent}\rule{17.2pt}{17.2pt}}
\put(377,63){\color{accent}\rule{17.2pt}{17.2pt}}
\put(397,63){\color{accent}\rule{17.2pt}{17.2pt}}
\put(397,23){\color{accent}\rule{17.2pt}{17.2pt}}
\put(417,43){\color{accent}\rule{17.2pt}{17.2pt}}
\put(377,23){\color{ink!16}\line(0,1){100}}
\put(377,23){\color{ink!16}\line(1,0){100}}
\put(397,23){\color{ink!16}\line(0,1){100}}
\put(377,43){\color{ink!16}\line(1,0){100}}
\put(417,23){\color{ink!16}\line(0,1){100}}
\put(377,63){\color{ink!16}\line(1,0){100}}
\put(437,23){\color{ink!16}\line(0,1){100}}
\put(377,83){\color{ink!16}\line(1,0){100}}
\put(457,23){\color{ink!16}\line(0,1){100}}
\put(377,103){\color{ink!16}\line(1,0){100}}
\put(477,23){\color{ink!16}\line(0,1){100}}
\put(377,123){\color{ink!16}\line(1,0){100}}
\put(427,134){\makebox(0,0){\sffamily\bfseries\footnotesize\color{ink} Side 2}}
\put(427,8){\makebox(0,0){\sffamily\footnotesize\color{ink} 5 occupied cells}}
\end{picture}
\caption{The lower row gives the input keys. The three highlighted edges $(0,5),(2,8),(4,7)$ have ending depths $1,2,2$ and starting depths $2,1,1$. Both cut inequalities are tight. The grids use the start as horizontal coordinate and the end as vertical coordinate.}
\end{figure}

\section{How many squares can contain edges?}
Use aligned blocks of width $b$ on both axes, shortening the last block if needed. Let $R(b)$ count the distinct pairs $(\floor{i/b},\floor{t/b})$ hit by edges. In this section all logarithms are to base two. Put $L(b)=1+\log^* b$, where $\log^*$ counts iterations until the argument is at most one.

\begin{thm}\label{grid}
For dyadic $2\le b\le n$,
\[
 R(b)=O\left(\frac{nL(b)}{\sqrt b}\right).
\]
Consequently $\sum_{2^j\le n,\,j\ge0}(j+1)R(2^j)=O(n)$.
\end{thm}

The next bound counts occupied fine squares using the lengths of chains inside coarser squares. Put $m=\ceil{n/b}$.

\begin{lem}\label{paths}
Let $B$ be a multiple of $b$. Select any edges whose endpoints lie in distinct $B$-blocks $U,V$. Give them labels $p,q\in\{1,\ldots,K\}$. Suppose that at fixed $(U,p)$ no two edges increase strictly in both coordinates, and likewise at fixed $(V,q)$. In each pair $U,V$ let $\lambda_{UV}$ be the largest number of occupied fine squares of side $b$ increasing strictly in both fine indices. The selected edges occupy at most
\[
 4Km+2K\sum_{U,V}\lambda_{UV}
\]
fine squares in total.
\end{lem}

\begin{proof}
Choose one representative per occupied fine square. Inside one pair $U,V$ number the fine rows and columns from one. Write $D(r,c)$ for the maximum strict chain length in the first $r$ rows and $c$ columns. This is nondecreasing and $1$-Lipschitz separately in each variable. At a represented square $(r,c)$ we have $D(r,c)\ge D(r-1,c-1)+1$ by appending that square. Charge the square to its $p$ label if
\[
 D(r-1,c)-D(r-1,c-1)=1.
\]
Otherwise $D(r,c)-D(r-1,c)=1$, and we charge its $q$ label.

For each $p$, order its squares by increasing $c$, breaking ties by decreasing $r$. Their $r$ values are nonincreasing by hypothesis. Follow the first displayed steps of $D$ in this order, including the zero steps. Between consecutive steps the value can drop by at most the decrease in $r$, plus one when $c$ ties. A tie forces a strict decrease in $r$. Hence all drops together cost at most twice the span in $r$. The path starts nonnegative and ends at most $\lambda_{UV}$, so the number charged is at most $\lambda_{UV}$ plus twice that span. For each $q$ follow the second kind of step in order of increasing $r$ with decreasing $c$ on ties. This costs at most $\lambda_{UV}$ plus twice its column span.

At fixed $U,p$, any internal row boundary contributes to a span for at most one $V$. Otherwise a square before the boundary in the earlier $V$ and one after it in the later $V$ give a forbidden strict increase. Summed over all pairs and labels the row spans cost at most $Km$. The column argument is symmetric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{grid}]
Put $t=2^{\ceil{(\log b)/2}}$ so $b\le t^2\le 2b$. Measure large block sizes in units of $b$. We first count fine squares whose endpoints are internal to a block of size $H$ but lie in distinct blocks of size $h$, where
\[
 h=t2^a,\qquad H=h2^s,\qquad 1\le s\le 2^{a/2}
\]
for integers $a\ge0,s\ge1$. If $h\ge m$ there are none. Otherwise select one edge per such square. Clip blocks to the input.

At each source block of size $h$ label the selected outgoing edges by ending depth. The cut after that block gives a depth sum at most its physical length. Give incoming edges at each target block their starting depths similarly. Discarding either label above $t$ thus costs at most $2n/t$. The remaining labels meet Lemma~\ref{paths} with $B=bh$, $K=t$.

Inside each $H$-block bisect down to size $h$. Each retained pair of different $h$-blocks crosses a unique split. Compute a separate ending depth at each split among the representatives crossing it. Discard depths above $T=ts$. At a given level the segments are disjoint, so these additional discards number at most $sn/T=n/t$ in total.

At a split with $u$ coarse blocks on the left and $v$ on the right, fix the difference of the two coarse indices. Maximum strict fine chains within each retained block pair on this diagonal concatenate into a strict chain of representatives across the split. Its length is at most $T$. There are at most $u+v$ diagonals. At any level at most $\ceil{m/h}\le2m/h$ coarse blocks participate, so
\[
 \sum_{U,V}\lambda_{UV}\le 2msT/h=2ms^2/2^a\le2m.
\]
Lemma~\ref{paths} and both discards give $O(mt)$ squares for this transition.

For $b\ge16$ start at $a=2$ and repeatedly replace $a$ by
$\min(7\log b,a+2^{\floor{a/2}})$ until $a=7\log b$. The first blocks contribute at most $4mt$ internal squares. Each transition obeys the conditions just proved. There are $O(L(b))$ transitions, since the untruncated exponents start $2,4,8,24$ and every two further steps take $a$ to at least $2^a$.

At final physical width $W=t b^8$ any remaining edges go between different blocks. For these repeat the two endpoint discards at threshold $t$. Each strict chain within a block pair has distinct $p$ labels, so Lemma~\ref{paths} bounds the exterior contribution including discards by
\[
 2n/t+4tm+2t^2 R(W).
\]
If $W\ge n$ there is no exterior. Otherwise apply descending induction with target $CnL(b)/\sqrt b$. Since $b^8\le W\le b^9\le2^{2^b}$ and $L(W)\le L(b)+2$, the recursive term costs at most $12b^{-5/2}$ times the target. Absorb it by choosing $C$ large enough, since $mt=O(n/\sqrt b)$. For $b<16$ use $R(b)\le n$. Weighted summability follows from convergence of $\sum_{j\ge1}(j+1)^2 2^{-j/2}$.
\end{proof}

\paragraph{How dense can one scale be?}
The square-root exponent cannot be improved by a fixed positive power. Take $t$ a power of two, $b=t^2$, and $n=2tb$. Use $2t$ consecutive blocks of length $b$ and value bands ordered
\[
  R_0<L_1<R_1<L_2<\cdots<R_{t-1}<L_t.
\]
The left half has blocks indexed $t,t-1,\dots,1$. Block $i$ contains an increasing run of $it$ keys in band $L_i$. Each right block uses bands $R_{t-1},\dots,R_0$ in that order, with $t-j$ increasing keys in band $R_j$. Within a right band use larger keys in later blocks. Pad each short block to $b$ by replacing its first key with a decreasing run of the required size in a small interval around it. After standardization the input is a permutation. Padding preserves every score on block boundaries.

On the last $x$ left blocks followed by the first $y$ right blocks, the optimum is
\[
 tx+(t-x)y.
\]
Indeed only one left block can contribute. Within each right block the bands occur in descending order, so at most one can contribute. After a choice in $L_i$ any such band $R_j$ has $j\ge i$, contributing at most $t-i$ keys. Choosing block $i\le x$ gives at most $ti+(t-i)y$, attained by using band $R_i$ in every right block if $i<t$, or no right keys for $i=t$. Take $i=0$ for an empty left selection. The expression is nondecreasing in $i$ because $y\le t$. The loss relative to the separate optima is $xy$. Taking successive differences in both variables gives one edge in each of the $t^2$ crossing squares. Thus $R(b)\ge n/(2\sqrt b)$. Selecting a square in each row and column realizes every pattern of order $t$ among the edges. Whether the factor $L(b)$ of Theorem~\ref{grid} is necessary remains open here.

\section{Encoding and counting}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Pad the grid to the next power of two, using no new edges. Store the root occupancy bit and, at each occupied nonleaf, write the four child bits in a fixed order. Traverse in preorder. There is at most one level above side $n$. The number of bits is bounded by
\[
 5+4\sum_{1\le j,\,2^j\le n} R(2^j)=O(n).
\]
A traversal knows the depth from the supplied $n$ and recovers the set of occupied unit cells. Lemma~\ref{matching} then determines the table. The paired representation uses two trees. The number of binary strings of length at most $m$ is less than $2^{m+1}$, so the count bound follows.

On a RAM with $\Theta(\log(n+2))$-bit words, decoding costs $O(n)$ operations with a depth-first stack of $O(\log(n+2))$ words beyond the output. Given the edges indexed by start, construction also takes linear time with linear temporary words. Begin with occupied unit cells sorted by row. When coarsening, parent rows occur consecutively. Within each parent row use a direct-address array by parent column, tagged with the current row and level, to create each parent once. Install child pointers and occupancy bits. Initialize the array once. The total work is linear by the same sum. Extracting edges from the input and supporting fast online queries are separate tasks.
\end{proof}

\paragraph{A four-component extension.}
For two permutations of the same alphabet, write the first in the ranks of the second. Its interval scores are one component of semi-local longest common subsequence comparison. The inverse gives the other interval component. For the suffix of $p$ starting at $l$ against ranks below $v$, the score is the number of final live points $(i,x)$ with label $i\ge l$ and tail key $x<v$, by the threshold invariant. The inverse gives the last component \cite[Defs.~4.3, 4.8 and 4.11, Thm.~4.10, pp.~45, 48--50]{tiskin}.

For each orientation record the two sets of live coordinates with two $n$-bit masks. Give every live label its decreasing starting length in key order. Their sum is at most $n$ by the potential proof. Write these positive lengths in unary ($d-1$ ones and a zero for $d$) in label order and again in key order. Labels at the same depth are increasing in key order, so matching occurrences at each depth restores all live points. Thus all four components together take $\Theta(n)$ bits. This argument does not cover arbitrary interior intervals on both axes at once.

\paragraph{Counting exactly in single-exponential time.}
The abstract of He \cite{he} describes a paired suffix-frontier update and a recurrence on sets of states. Here we retain multiplicities of rank histories and bound the number of states using the geometry above. Keep a state consisting of the observed tables so far and the two labelled tail lists for increasing and decreasing subsequences. Also retain the current key ranks of the occupied slots. At length $s$ the tables and lists jointly have $2^{O(s)}$ possibilities by the preceding arguments. Given a new last rank, shift the old ranks at least that large and perform the two updates in their respective orders, using the complementary insertion rank for the reversed order. Each loss determines the new column of scores. Merge states agreeing on every field by sorting, adding multiplicities. Every permutation corresponds to exactly one rank history, since removing the last element and standardizing inverts a step. Projection onto the tables and summation give exact class sizes and counts in $2^{O(n)}$ time and space, including polynomial costs for arithmetic on integers at most $n!$. The algorithm is a consequence of the state bound. It leaves efficient counting at large $n$ unresolved.

\section{What interval-length probes reveal}
Suppose $p$ is hidden. Each probe gives just $F_p(l,r)$ for a chosen pair. The task is to recover a lossless representation of the single table $F_p$. We count scalar calls. In a round all calls must be fixed before seeing any of that round's answers. The algorithm has no other access to the keys.

\begin{thm}\label{oracle}
The deterministic worst-case number of probes is $\Theta(n)$ adaptively and $n^2/8+O(n)$ for a probe set chosen using $n$ alone. With $O(n)$ probes the optimal number of rounds is $\Theta(\log\log(n+4))$. The round lower bound holds also for a worst-input expected linear budget with probability of error at most a fixed $\varepsilon<1/2$ on every input.
\end{thm}
\begin{proof}
Put $H(i,j)=j-i-F_p(i,j)$ for $i\le j$ and zero otherwise. By Lemma~\ref{matching} this counts edges with start at least $i$ and end below $j$. Four corners give the occupancy count of any square, clipping to the input. Treat the padded root as active unconditionally, and the diagram at $n=1$ as empty. At a square of side $2^e$ with $e>0$, directly examine children of side $2^{\max(0,e-1-\floor{e/8})}$. Continue only in occupied children. Each parent has at most $4\cdot2^{e/4}$ such children. By Theorem~\ref{grid} the total probe count below the padded root is bounded by a constant times
\[
 n\sum_{e\ge1} e\,2^{-e/4}=O(n).
\]
A root above $n$ separately costs $O(n^{1/4})$ probes. Exponents decrease by a constant fraction, so the probes can be grouped into the stated number of rounds. Conversely form a direct sum of $\floor{n/3}$ independent choices between $(0,2,1)$ and $(1,0,2)$, plus a fixed remainder. Each whole block scores two, so a probe sees at most two choices at its ends. Flipping any untouched choice preserves the transcript but changes a length-two score.

For a fixed set take all nonempty intervals whose endpoints lie among $0,2,4,\ldots$ and $n$. To interpolate the effect of appending a pair, write $A,B$ for the scores before and after both keys and $D$ for the pair's own score. After its first key the score is $\max(A,B+1-D)$. For a decreasing pair the first key can replace the second at the end of a chain. For an increasing pair any improvement at the first key extends again at the second. If the first key gives no improvement then $B\le A+1$. Reverse both axes for prepending. Fill missing right endpoints first for sampled starts and then missing starts for all ends, using known empty and singleton scores. The number of probes is $\binom{\ceil{n/2}+1}{2}$.

For necessity take the following two permutations. In each string at right, row $i$ lists $F(i,r)$ for $r=i+1,\ldots,9$, with rows separated by spaces. The entries follow by patience insertion from each start.
\[
\begin{array}{c@{\quad}l}
 452830716 & \texttt{122333333 11222333 1222333 111223 11223 1223 112 12 1}\\
 453820716 & \texttt{122333333 11222223 1222223 111223 11223 1223 112 12 1}
\end{array}
\]
The discrepancies occupy precisely $\{1,2\}\times\{7,8\}$. Replace the key $8$ by a descending run of $h+1$ largest keys. Any interval meeting the run projects to the base with that run collapsed to one key, so both distinguishing right boundaries shift by $h$. Prepend $u$ decreasing larger keys and append $v$ decreasing smaller keys. No increasing chain joins the padding to the middle, and an interval touching both the padding and the middle cannot have both distinguishing boundaries. Thus for any odd $i,j$ with $1\le i$, $i+6\le j\le n-2$, take $u=i-1$, $h=j-i-6$, $v=n-j-2$. The only discrepancies are on $\{i,i+1\}\times\{j,j+1\}$. These windows are disjoint and number $n^2/8+O(n)$. A fixed set must hit each one. The remaining round lower bound follows below.
\end{proof}

\subsection*{Why linear probing needs many rounds}

We use a block argument related to the parallel merging lower bound of Borodin and Hopcroft \cite[Thm.~2 and Lemmas~2--3, pp.~138--140]{bh}. For an earlier use of corners to detect planted cells in orthogonal counts see Driemel et al.\ \cite[proof of Lem.~15, p.~12]{range}. Here the information comes from lengths. We must hide the subproblems even from queries cutting through the groups of positions used to encode them.

\paragraph{A prefix-count problem.}
Let $\pi$ be a hidden permutation of size $m$. A probe returns
\[
 D(X,Y)=\#\{x<X:\pi(x)<Y\}.
\]
For a cap of $r\ge1$ rounds choose positive integers $q_1,\ldots,q_r$. A leaf is an independent fair choice of $(0,1)$ or $(1,0)$. Build a parent at level $\ell$ with $q=q_\ell$ children of size $b$ using $2q$ blocks of $b$ rows and as many blocks of columns. Choose an independent uniform offset $t$ from $0,\ldots,q-1$. In block row $q+a$ put child $a$ in block column $t+a$ for $0\le a<q$. Fill the first $q$ block rows with identity blocks in the remaining block columns in increasing order. The root has
\[
 m=2^{r+1}\prod_{\ell=1}^r q_\ell,\qquad \LDS(\pi)\le k=r+2.
\]
Indeed the filler is increasing and a decreasing chain in the other rows uses only one child.

A probe can depend on a child only when both cuts are strictly internal to its block. All other intersections see a whole side or an empty projection, so their counts follow from the block permutation. For any address at most one choice of $t$ permits entry into an active child, since its row fixes $a$.

Give the algorithm extra information. The root starts live. After it fixes batch $\ell$, disclose every current live parent's offset and the entire subtree of every child entered by that batch. The untouched children become the new live parents. This suffices to give all the answers, and live subtrees keep their original independent laws since entry depends only on the parent's offset.

Let $T_\ell=\prod_{j<\ell}q_j$ and let $Z_\ell$ be the number of live parents divided by $T_\ell$. Given the history, coins and batch, a probe enters at most one live child with probability at most $1/q_\ell$. For a batch of size $P_\ell$,
\[
 \mathbb E[Z_{\ell+1}\mid\text{history and batch}]
 \ \ge\ Z_\ell-\frac{P_\ell}{T_\ell q_\ell^2}.
\]
Summing this inequality in expectation, with $Z_1=1$, bounds the expected fraction of hidden leaves from below by one minus the expected total cost divided by $\min_\ell T_\ell q_\ell^2$. If any leaf remains hidden after $r$ rounds, at least one independent fair bit is still required for recovery. The indicator of that event dominates $Z_{r+1}$. Thus an algorithm with worst-input error at most $\varepsilon<1/2$ needs worst-input expected probe count at least
\[
 (1-2\varepsilon)\min_\ell T_\ell q_\ell^2.                         \tag{1}
\]

\paragraph{Prescribing a list of live labels.}
For any permutation $f$ of $m$ chronological labels with $\LDS(f)\le k$, we can realize $f$ in key order at the end of the scan of Lemma~\ref{matching}, using $m$ consecutive decreasing groups of $k$ keys each, one group per label. The surviving label from each group is its last position. Only the labels' relative order matters.

For inverse bubble passes, compare the record choices of Bouvel, Cioni and Ferrari \cite[journal Thm.~5 and Cor.~6, pp.~6--7]{bcf}. Assign each slot a fixed, disjoint key interval in slot order. To construct our groups, undo the current maximum $M$ until removed, working from the largest label down. If $M$ is last, record its key and pop it. Otherwise write its suffix using its successive left-to-right records $x_i$ and intervening lists $B_i$. Record the key of $M$ and replace that key by a fresh one just above it in the same slot interval. Rotate the entries on just the slots of $M,x_1,\ldots,x_p$ one place to the left. For example,
\[
 M\,x_1 B_1\,x_2 B_2\,x_3 B_3
 \quad\longrightarrow\quad
 x_1\,x_2 B_1\,x_3 B_2\,M B_3 .
\]
The moved $M$ is an earlier copy. In the forward comparator pass each carry crosses its smaller gap entries unchanged, is deposited at the next record slot, and the older maximum is lost. A reversed pop appends a key beyond all surviving slots. A reversed rotation inserts just below the key in the same slot, so that key is the first larger tail. Thus reversing the key records realizes the prescribed list, regarding the temporary copies as earlier timestamps in the same group.

This undo never increases the decreasing length. The moved records followed by $M$ increase, so at most one occurs in a decreasing chain. If the chain uses a moved $x_i$ and a member of the gap $B_{i-1}$ it crossed, replace $x_i$ by $x_{i-1}$ in the old list. This is smaller than $x_i$ and dominates the gap. Otherwise move the chosen entry back to its old place, including the case of $M$. Every other selection retains its order. Also the decreasing length strictly after $M$ falls by at least one on each rotation, since $x_p$ preceded and dominated $B_p$. This gives at most $k$ keys per group including the pop. Their slot indices strictly increase during undo, so in forward time the group decreases. Pad to $k$ by replacing its first key with a decreasing run in a tiny band around it. Only the final copy of an inflated key survives its immediate repetitions. Standardize the resulting keys.

\paragraph{Realizing all probes.}
Partition the points $(x,\pi(x))$ into layers $h=1,\ldots,k$ by decreasing subsequence length ending there in row order. Each layer increases in both coordinates. Write $X_h,Y_h$ for the counts of its points with $x<X$ and with $\pi(x)<Y$, respectively. Then
\[
 D(X,Y)=\sum_h\min(X_h,Y_h),\qquad
 X+Y-D(X,Y)=\max_{0\le t\le k}
 \left(\sum_{h\le t}X_h+\sum_{h>t}Y_h\right).
\]
For the second identity, $X_h>Y_h$ gives a point with $x<X$ and $\pi(x)\ge Y$. Its predecessors along a longest decreasing chain give such a point at every smaller depth. Thus the maximizing choices can be separated by one threshold.

Order disjoint key bands $B_1<A_1<\cdots<B_k<A_k$. In the left half prescribe the list of labels $m-1-x$ by increasing layer, within a layer by decreasing $x$. Put its slots in their respective $A$ bands. For the right half prescribe $m-1-\pi(x)$ by decreasing layer and, within a layer, decreasing $\pi(x)$. Reverse both positions and key order after building that half, mapping its slots to the corresponding $B$ bands. Both pre-reversal lists have at most $k$ increasing runs. In the undo construction all auxiliary keys of a slot stay in its band.

An interval inside one half scores precisely the number of groups met. The entire half has a chain using each group once, and a partial first or last group can use its smallest or largest key, respectively. A single partial group scores one. The same replacement at the two outer ends of a crossing interval allows the entire groups there to be used for computing its score. If the interval includes $L$ positions on the left and $R$ on the right, put $X=\ceil{L/k}$ and $Y=\ceil{R/k}$.

At a key gap add the best left length below it to the best right length above it. Maximizing this sum gives the interval score by splitting an increasing chain at the join. Moving the gap across a $B$ band can only decrease the sum, and across an $A$ band can only increase it. It suffices to use gaps between pairs of bands. By the threshold invariant, the selected left suffix contributes exactly $X_h$ tails in each included $A_h$, and reversal gives $Y_h$ for each included $B_h$ on the right. Thus the answer is $X+Y-D(X,Y)$. This simulates \emph{every} interval probe with at most one prefix count, at an address chosen before seeing the answer. Conversely full groups expose every $D(X,Y)$, and unit differences recover $\pi$.

\paragraph{Completion of Theorem~\ref{oracle}.}
The construction uses $2mk$ positions. For $n\ge C_r=4(r+2)4^r$ put
\[
 A=(n/C_r)^{1/(2^r-1)},\qquad q_\ell=\ceil{A^{2^{r-\ell}}}.
\]
Rounding costs at most a factor $2^r$ in the product, so the size is at most $n$. Pad by a final identity in direct sum, which adds a known length to any crossing answer. Every $T_\ell q_\ell^2$ is at least $A^{2^r}$. Thus for fixed $r$ and fixed error below $1/2$ the cost is $\Omega_r(n^{1+1/(2^r-1)})$. A budget of $Kn$ forces $A\le KC_r/(1-2\varepsilon)$ and hence $\log n=O(2^r(r+1))$. This last bound also holds for $n<C_r$. The required $\Omega(\log\log n)$ rounds follow. This argument uses no restriction on internal computation, but the keys must be hidden. \hfill$\square$

\section{A strict refinement of the paired invariant}
\label{sep}
Restrict a word to an interval of \emph{letters} by deleting all other letters. Equality of the two monotone lengths on every such restriction is called RID \cite{bs}. On permutations, transposing the plot exchanges RID and CID. The K-Knuth congruence of Buch and Samuel \cite[Def.~5.3, pp.~21--22]{buch} allows the following reversible substitutions inside arbitrary words, with $x<y<z$ for the last two:
\[
 x\leftrightarrow xx,\quad xyx\leftrightarrow yxy,\quad
 xzy\leftrightarrow zxy,\quad yxz\leftrightarrow yzx .
\]
This equivalence implies RID \cite[Lem.~5.5 and \S6.4, pp.~22, 28]{buch}, \cite[Props.~37 and 40, p.~12]{gaetz}. Gaetz et al.\ give a general decision procedure \cite[Thm.~50 and Alg.~1, pp.~15--16]{gaetz}. Here we give small, directly checkable certificates for a different question. The converse fails even when \emph{both endpoints are permutations}, though intermediate words may have repetitions.

\begin{prop}\label{separation}
In the alphabet $1,\ldots,13$ take
\[
\begin{array}{r@{\;=\;}rrrrrrrrrrrrr}
 u&9&13&5&10&12&4&6&8&11&1&2&3&7\\
 v&9&13&5&8&12&4&6&10&11&1&2&3&7 .
\end{array}
\]
These have equal RID signatures and are K-Knuth inequivalent. For every $k\ge1$ a single RID class of permutations of size $13k$ meets at least $2^k$ K-Knuth classes.
\end{prop}

\begin{proof}
For the first check, restrict each word to each of the 91 nonempty letter intervals. The rows below start at the left endpoint $i=1,\ldots,13$ and range over right endpoints $j=i,\ldots,13$. Each pair of digits gives the common increasing and decreasing length. They can be computed by testing every subsequence, or applying the tail rule to both orders.
\begin{center}\small\ttfamily\begin{tabular}{r@{\quad}l}
1 & 11\ 21\ 31\ 32\ 33\ 33\ 43\ 43\ 44\ 44\ 44\ 44\ 44\\
2 & 11\ 21\ 22\ 23\ 23\ 33\ 33\ 34\ 34\ 44\ 44\ 44\\
3 & 11\ 12\ 13\ 23\ 33\ 33\ 34\ 34\ 44\ 44\ 44\\
4 & 11\ 12\ 22\ 32\ 32\ 33\ 33\ 43\ 43\ 44\\
5 & 11\ 21\ 31\ 32\ 33\ 33\ 43\ 43\ 44\\
6 & 11\ 21\ 22\ 23\ 23\ 33\ 33\ 34\\
7 & 11\ 12\ 13\ 23\ 33\ 33\ 34\\
8 & 11\ 12\ 22\ 32\ 32\ 33\\
9 & 11\ 21\ 31\ 32\ 33\\
10 & 11\ 21\ 22\ 23\\
11 & 11\ 12\ 13\\
12 & 11\ 12\\
13 & 11\\
\end{tabular}\end{center}

For the negative certificate use the finite action in the appendix. Starting in each of the 122 states, each side of each of the $13+\binom{13}{2}+2\binom{13}{3}=663$ nontrivial displayed identities has the same effect. The check is spelled out there. Thus a replacement after any prefix preserves the state, and reading any common suffix preserves equality. From state zero the two words finish at 121 and 1. This excludes any path, regardless of intermediate length.

Take direct sums of $k$ independent block choices. Restricting to any letter interval gives a direct sum of corresponding restrictions. Increasing lengths add and decreasing lengths take the maximum. Hence all signatures agree. Restricting a K-Knuth move to a contiguous letter interval gives a permitted move, an equality, or an idempotence step. Restriction to the first differing block therefore distinguishes every two choices.
\end{proof}

\paragraph{The first discrepancy.}
An exhaustive computation with explicit paths shows that size thirteen is minimal among permutations. Here are the last four rows of the computation. The middle column counts distinct RID signatures. The last column counts K-Knuth classes meeting permutations.
\[
\begin{array}{r|rr}
 n& C_n& K_n\\\hline
 10&8\,006&8\,006\\
 11&28\,018&28\,018\\
 12&101\,010&101\,010\\
 13&372\,356&372\,360
\end{array}
\]
For reproducibility we describe the certification procedure separately from Proposition~\ref{separation}. Use standard Young tableaux, reading rows from bottom to top, each from left to right. By Knuth's theorem \cite[Thm.~6 and proof, pp.~723--724]{knuth}, each permutation is equivalent to the reading word of its insertion tableau. On distinct letters its Knuth moves are allowed here. Thus these words cover the inputs. The computation builds a covering set starting with the empty word. Insert a fresh rank into the alphabet, shift all former ranks at least that large up by one, append the fresh letter and take the row word of the resulting insertion tableau. Keep each distinct result once. Every permutation is covered by deleting its last letter, standardizing the prefix and applying induction, since strictly increasing relabelings and adjoining a letter preserve the moves.

At each size lift proved equivalences from one size smaller by opening a gap in the alphabet and adjoining the missing letter at either end of both words. Apply ordinary insertion again. Join the resulting representatives, then join the endpoints of the supplied explicit rewrite paths. There are 102 paths with 36,557 checked elementary steps in all. For every component compare every letter interval in both monotone directions. Through size twelve, each signature has one component. At size thirteen, exactly four signatures have two each, and the others have one. Four finite actions separate the four remaining pairs. Thus the answer does not depend on whether a search for paths was exhaustive. The supplement includes all actions and paths and a Python implementation of the coverage check. A separate implementation that grows tableaux by adding the largest entry at each possible corner gave the same counts. All four separations have Lean proofs independent of the census.

For clarity, the remaining pairs follow in hexadecimal notation, one digit per letter. The last column gives the increasing lengths on the first two and first three positions of either inverse. The pair in Proposition~\ref{separation} has $(2,3)$, distinguishing all four signatures with only two probes.
\[
\begin{array}{ccc}
\mathtt{8c49d357b126a}&\mathtt{8c47b359d126a}&(2,2)\\
\mathtt{ad69b257c1348}&\mathtt{ab67d259c1348}&(1,2)\\
\mathtt{7b3ac268d1459}&\mathtt{7b38c26ad1459}&(1,1)
\end{array}
\]

There is also an asymptotic consequence. Let $S_n$ count RID signatures meeting at least two K-Knuth classes. Set $C_0=K_0=1$. For $n\ge13$ attach a suffix with any RID signature by direct sum to each of the four split signatures. Different pairs of signatures are recoverable by restriction. A suffix meeting $a$ K-Knuth classes yields a combined signature meeting at least $2a$. Thus
\[
 S_n\ge4C_{n-13},\qquad K_n-C_n\ge4K_{n-13}
\]
since $2a-1\ge a$. The same reasoning with the single appendix certificate gives both bounds with coefficient one. By supermultiplicativity $K_n^{1/n}$ has a limit, possibly infinite. Taking roots and using the trivial upper bounds shows that $S_n$ has the same exponential rate as $C_n$, and $K_n-C_n$ the same rate as $K_n$. This leaves open whether the rates of $C_n$ and $K_n$ differ.

\section{Interpretation and prior work}
\paragraph{Descent sets.}
For clarity we give a direct proof of the equivalence in \cite[Cor.~4.17, Prop.~4.18]{ms}. A comparison word of a subsequence records each step as up or down. For length $h$ the descent set must be a subset of $\{1,\ldots,h-1\}$. Use maximum zero if no subsequence has that exact set. Knowing the maximum length for each exact descent set tells whether any given comparison word occurs. The maximum for its descent set must be at least the requested length, and truncation suffices. Conversely the collection of words determines those maxima. An increasing chain of length $k$ can occur in $[l,r)$ exactly when some comparison word can be realized with $l$ elements before an increasing segment of $k$ elements and $n-r$ after it. Necessity uses all original positions outside the interval. Sufficiency follows by counting the available positions on each side. The decreasing case is identical.

In the opposite direction, decompose a requested comparison word into maximal runs of equal signs. For a first run of $s$ steps find the earliest position $j$ completing a monotone chain of $s+1$ terms in that direction. Failure is decisive. Otherwise test the remaining word in the suffix starting at $j$. Any realization gives such a suffix realization. Conversely, for an upward first run, combine its witness ending at $j$ with the suffix witness beginning at $k\ge j$, using the larger of the two proposed turning values. This preserves the ascent into the turn and the descent out of it, and the chosen position lies between its two neighbors. Use the smaller value for a downward first run. The final run only needs the monotone length test. These tests use just the paired interval table. Compare the run conventions in \cite[Alg.~4.14 and Ex.~4.15, p.~14]{ms}.

\paragraph{Earlier representations.}
Pivotal points and the semi-local permutation representation already give linear numbers of coordinates \cite[Cor.~2.2, p.~5]{ctz}, \cite[pp.~48--50]{tiskin}. Endpoint uniqueness alone allows $m!$ matchings from the first $m$ positions to the last $m$. Even the formula of Lemma~\ref{matching} applied to these matchings gives unit endpoint gains and recovers each matching. Lemma~\ref{cuts} rules out, for example, the order-preserving matching as soon as $m>1$.

The four child bits use the subdivision of the standard $k^2$-tree at $k=2$ \cite[\S\S2--3]{quad}. Occupied dyadic boxes are also used in adaptive sorting \cite[proof of Thm.~46, p.~34]{reg}. The issue specific to this problem is summability for the \emph{output} differences of all permutations. The potential itself is familiar. On a standardized live list of width $m$ it is $\binom{m+1}{2}$ minus the Rajchgot index of the complemented list \cite[Lem.~4.1 and Cor.~4.2, pp.~2, 12]{psw}. We use its behavior under the moving suffix update and its conversion into two local constraints.

\paragraph{Other descriptions.}
Transposing the permutation plot turns positional intervals into value intervals. With distinct letters weak and strict increasing subsequences agree. Hence $A_n$ counts the multilinear grammic or cloaktic classes \cite[Thm.~3.12 and Rem.~3.14]{jm}, \cite[Def.~5.1]{izh}. Reversing the inverse word converts the same test to strict decreasing subsequences on letter intervals, the stylic test restricted to elements admitting permutation representatives \cite[Lem.~3.1 and Thm.~3.5]{air}. Counting all full-support stylic classes instead allows repeated letters and gives the Bell number \cite[Cor.~8.5, p.~15]{abr}. The archived abstract of He \cite{he} describes a paired subset recurrence and direct sums. It separates the $4^n$ state bound for a different statistic from the interval recurrence. We could not inspect the removed full deposit.

\section{Verification and contributions}\label{verification}
\paragraph{Formal scope.}
For a permutation represented by $n$ distinct ranks in $[0,n)$, the Lean development proves a fixed binary code of length $7\,410\,100n+1$ whose equality forces equality of the increasing scores. Concatenating two codes gives the paired bound. The constants are loose. The proofs of \texttt{Linear.CI}, \texttt{Linear.CID}, \texttt{Linear.lower} and \texttt{Linear.lowerPair} bound finite covers of the actual tables above and below. They use a weaker summable occupancy estimate and a level-order code. They do not certify the running time of the traversal in Section~4.

For each of the four pairs the formal statements verify the inverse permutations, equality of all positional scores in both orders for the inverses and inequivalence of the original words under arbitrary contextual rewrites. Letters in the sources start at zero. The theorem \texttt{Four.four} distinguishes the four signatures by their two prefix scores. The direct sums and limiting arguments are mathematical deductions outside the formalization.

\paragraph{Reproduction.}
In the supplementary directory \texttt{anc/}, run \texttt{python3 check.py} with Lean 4.13.0 and its standard library to rebuild the proofs. Run \texttt{python3 census.py} to check the four finite actions, the positive paths and the complete census. The option \texttt{--links} checks just the certificates and lists the resulting links. Run \texttt{python3 examples.py} for finite tests of the geometry, the two fixed-probe witnesses and the simulation of interval queries. The Python scripts use the standard library of Python 3.9 or later with assertions enabled.

\paragraph{Methodology.}
Muhammad Meeran directed the investigation and requested independent checks of the arguments, computations and prior work. The contributor has checked and understood some parts of the work. OpenAI's ChatGPT and Codex developed the mathematical arguments, searched the literature, selected references, wrote the manuscript and produced and ran the Lean, Python and C\raisebox{.2ex}{\scriptsize++} checks. Twelve internal AI reviews and subsequent follow-up checks shared the earlier research record. There has been no independent human peer review. Lean 4.13.0 verifies linear information bounds and four K-Knuth separations. The minimality census is computational. The sharper geometric estimate and the probe bounds rely on written mathematical proofs outside Lean. We make no claim of priority.

\clearpage
\appendix
\section{Finite certificate for Proposition~\ref{separation}}
Each line segment begins with a three-digit \emph{decimal} state number. Read the following string in pairs of \emph{hexadecimal} digits. Pair $x$ gives the next state on letter $x$, starting at $x=1$. For example, state zero on input 9 goes to state 3. The table contains the whole certificate.

\begin{center}\ttfamily\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{5pt}\begin{tabular}{lll}
000\ 01010101020101010301010101 & 041\ 3B0101290129013D012901013E & 082\ 525F014E015901620152016452\\
001\ 01010101010101010101010101 & 042\ 3C01012A012A0101013F01012A & 083\ 60010153010101530101016553\\
002\ 04010105020101010601010101 & 043\ 3801013D0101012B0101010140 & 084\ 64010154015A01660101015401\\
003\ 01010101070101010308010109 & 044\ 3901013E012C0140012D01412C & 085\ 62010101010101550101016655\\
004\ 04010101010101010A01010101 & 045\ 3A01013F01010101012D01412D & 086\ 63010165010101010101015601\\
005\ 04010105010101010B01010101 & 046\ 2E010101013B0101012E010142 & 087\ 57010101016701010101015701\\
006\ 0A01010B070C0101060D01010E & 047\ 2F010101013C0101434401012F & 088\ 584B0101015801010159010158\\
007\ 0A01010F070C01010710010111 & 048\ 42010130013E01010132014530 & 089\ 595F0101015901620159016759\\
008\ 01010101100101010108010112 & 049\ 43010131014601013132010131 & 090\ 67010101015A01660101015A01\\
009\ 01010101110101010101010109 & 050\ 44010132014701010132014532 & 091\ 015B685B010101010101010169\\
010\ 0A010101011301010A14010115 & 051\ 01010145010101010101013301 & 092\ 015C01690101015C0101016A5C\\
011\ 0A01010B010C01010B16010117 & 052\ 01340101010101480134010149 & 093\ 015D685B0101015D010101016B\\
012\ 13010118010C0101011901011A & 053\ 0135010101010101014A01014B & 094\ 015E01010101016B015F016C5E\\
013\ 1401011610190101010D01011B & 054\ 364A01360101014C013601014D & 095\ 015F01010101016D015F016C5F\\
014\ 15010117111A0101010101010E & 055\ 374B013701010101014E010137 & 096\ 606B0160010101600101016E60\\
015\ 1C01010F011801010F1D01011E & 056\ 3848014C01010138010101014F & 097\ 616C01610101016F0101016101\\
016\ 1401011D10190101011001011F & 057\ 3949014D0139014F013A015039 & 098\ 626D0101010101620101016F62\\
017\ 1501011E111A01012021010111 & 058\ 3A01014E01010101013A01503A & 099\ 636A016E010101010101016301\\
018\ 010101011F0101010101010112 & 059\ 3B4A0136013B014C013B010151 & 100\ 646C01610167016F0101016401\\
019\ 13220123011301010124010125 & 060\ 3C4B0137013C0101015201013C & 101\ 6E010165010101660101706501\\
020\ 14010101012401010114010126 & 061\ 4C01013D0101013D0101010153 & 102\ 6F010101010101660101706601\\
021\ 15010101012501010101010115 & 062\ 5101013E013E0153013F01543E & 103\ 676C01010167016F0101016701\\
022\ 14010116011901010116010127 & 063\ 5201013F01470155013F01543F & 104\ 01016801010101010101010171\\
023\ 15010117011A01010101010117 & 064\ 4F010153010101400101015640 & 105\ 01697169010101010101017269\\
024\ 2801011801180101012901012A & 065\ 50010154010101010101014101 & 106\ 016A0172010101010101016A01\\
025\ 240101290119012B011901012C & 066\ 42010101015101010144015742 & 107\ 016B71690101016B010101736B\\
026\ 2501012A011A0101012D01011A & 067\ 43010101015801014344010143 & 108\ 016C0101010101740101016C01\\
027\ 260101271F2C0101010101011B & 068\ 44010101015901010144015744 & 109\ 016D71010101016D010101746D\\
028\ 1C010101012801011C2E01012F & 069\ 57010145015A01010101014501 & 110\ 6E73016E0101016F0101756E01\\
029\ 2E01011D01290101011D010130 & 070\ 58010101014601010147010146 & 111\ 6F7401010101016F0101756F01\\
030\ 2F01011E012A0101313201011E & 071\ 59010101014701550147015A47 & 112\ 75010101010101010101700101\\
031\ 260101301F2C0101012101331F & 072\ 0148015B01010148010101015C & 113\ 01017101010101010101017671\\
032\ 01010131010101012021010120 & 073\ 014901010101015C0101010149 & 114\ 01727672010101010101777201\\
033\ 01010132010101010121013321 & 074\ 014A01010101015D014A01015E & 115\ 01737672010101740101777301\\
034\ 01220101010101010134010101 & 075\ 014B010101010101015F01014B & 116\ 01747601010101740101777401\\
035\ 23350123010101010136010137 & 076\ 4C5D014C0101014C0101010160 & 117\ 75770101010101010101750101\\
036\ 24340136012401380124010139 & 077\ 4D5E014D01010160014E01614D & 118\ 01017601010101010101787601\\
037\ 2501013701250101013A010125 & 078\ 4E5F014E01010162014E01614E & 119\ 01777801010101010101770101\\
038\ 26010101013901010101010126 & 079\ 4F5C01600101014F010101634F & 120\ 01017801010179010101780101\\
039\ 26010127012C01010101010127 & 080\ 50010161010101010101015001 & 121\ 01010101010179010101010101\\
040\ 2835012301280101013B01013C & 081\ 515E014D015101600152016451 & \\
\end{tabular}\end{center}

\noindent To check it, let $T(q,w)$ start at $q$ and follow the entries of $w$ from left to right. For each $0\le q<122$, test
\begin{align*}
 T(q,x)&=T(q,xx) &&(1\le x\le13),\\
 T(q,xyx)&=T(q,yxy) &&(1\le x<y\le13),\\
 T(q,xzy)&=T(q,zxy) &&(1\le x<y<z\le13),\\
 T(q,yxz)&=T(q,yzx) &&(1\le x<y<z\le13).
\end{align*}
All 80,886 tests give equality. Finally check $T(0,u)=121$ and $T(0,v)=1$.


\begingroup\small
\begin{thebibliography}{99}
\bibitem{abr} A. Abram and C. Reutenauer. The stylic monoid. \arxiv{2106.06556v2}.
\bibitem{air} T. Aird and D. Ribeiro. Tropical representations and identities of the stylic monoid. \emph{Semigroup Forum} 106 (2023), 1--23. \arxiv{2206.11725v2}.
\bibitem{bh} A. Borodin and J. E. Hopcroft. \href{https://www.cs.toronto.edu/~bor/Papers/routing-merging-sorting.pdf}{Routing, merging, and sorting on parallel models of computation}. \emph{J. Comput. Syst. Sci.} 30 (1985), 130--145.
\bibitem{bs} J. S. Bloom and D. Saracino. Strictly increasing and decreasing sequences in subintervals of words and a conjecture of Guo and Poznanovi\'c. \arxiv{2204.05259v3}.
\bibitem{bcf} M. Bouvel, L. Cioni and L. Ferrari. Preimages under the bubblesort operator. \emph{Electron. J. Combin.} 29(4), P4.32 (2022). \arxiv{2204.12936v1}.
\bibitem{quad} N. R. Brisaboa, S. Ladra and G. Navarro. \href{https://users.dcc.uchile.cl/~gnavarro/ps/spire09.1.pdf}{$k^2$-trees for compact Web graph representation}. SPIRE, 2009.
\bibitem{buch} A. S. Buch and M. J. Samuel. $K$-theory of minuscule varieties. \arxiv{1306.5419v1}.
\bibitem{ctz} A. Carmel, D. Tsur and M. Ziv-Ukelson. Dynamic all scores matrices for LCS score. \arxiv{1808.03553v1}.
\bibitem{range} A. Driemel, M. Monemizadeh, E. Oh, F. Staals and D. P. Woodruff. Range counting oracles for geometric problems. \arxiv{2504.15292v1}.
\bibitem{gaetz} C. Gaetz, M. Mastrianni, R. Patrias, H. Peck, C. Robichaux, D. Schwein and K. Y. Tam. K-Knuth equivalence for increasing tableaux. \emph{Electron. J. Combin.} 23(1), P1.40 (2016). \href{https://doi.org/10.37236/4805}{doi:10.37236/4805}.
\bibitem{he} Z. He. Compressed patience frontiers for subsequence distributions and interval equivalence. \href{https://api.datacite.org/dois/10.5281/zenodo.25142810}{DataCite metadata, DOI 10.5281/zenodo.25142810}, 13 December 2026. Abstract only.
\bibitem{izh} Z. Izhakian. Tropical plactic algebra, the cloaktic monoid, and semigroup representations. \arxiv{1701.05156v1}.
\bibitem{jm} M. Johnson and A. Malheiro. A new approach to the grammic monoid. \arxiv{2511.22514v1}.
\bibitem{knuth} D. E. Knuth. \href{https://msp.org/pjm/1970/34-3/pjm-v34-n3-p09-s.pdf}{Permutations, matrices, and generalized Young tableaux}. \emph{Pacific J. Math.} 34 (1970), 709--727.
\bibitem{ms} K. Menon and A. Singh. Descent-restricted subsequences via RSK and evacuation. \arxiv{2602.04767v2}.
\bibitem{psw} O. Pechenik, D. E. Speyer and A. Weigandt. Castelnuovo--Mumford regularity of matrix Schubert varieties. \arxiv{2111.10681v1}.
\bibitem{tiskin} A. Tiskin. Semi-local string comparison. Algorithmic techniques and applications. \arxiv{0707.3619v21}.
\bibitem{reg} I. van der Hoog, E. Rotenberg and D. Rutschmann. Adaptive sorting, also in the BST model. \arxiv{2610.15828v2}.
\end{thebibliography}
\endgroup
\end{document}